\documentclass[11pt,a4paper]{article}
\usepackage[top=25mm,bottom=24.5mm,left=26mm,right=26mm,headheight=15pt,headsep=14pt,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,booktabs,xcolor}
\definecolor{deep}{HTML}{15374C}
\definecolor{sea}{HTML}{006A67}
\usepackage[unicode,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Minimum dissipation for a reversible binary signal. A strict gap between exact and approximate realization},pdfauthor={Zhonghan Wang},pdfkeywords={hidden Markov chain, entropy production, path law, time reversal}}
\newcommand{\shorttitle}{Minimum dissipation for a reversible binary signal}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-3ex plus -0.6ex minus -.3ex}{1.2ex plus .25ex}{\sffamily\large\bfseries\color{deep}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2.3ex plus -.4ex minus -.2ex}{.9ex plus .2ex}{\sffamily\normalsize\bfseries\color{sea}}}
\def\ps@brief{\def\@oddhead{\hbox to\textwidth{\small\sffamily\color{deep}\shorttitle\hfil\color{sea}\thepage}}\let\@evenhead\@oddhead\def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\allowdisplaybreaks[1]
\theoremstyle{definition}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\one}{\mathbf{1}}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\vis}{\mathrm{v}}
\newcommand{\Palm}{\mathbb P_{\vis}}
\newcommand{\EV}{\mathbb E_{\vis}}
\newcommand{\la}{\lambda}

\newcommand{\Bcal}{\mathcal B}
\newcommand{\Qcal}{\mathcal Q}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\fix}{P_{2,10^{-80}}}
\newcommand{\cc}{\mathsf C}
\newcommand{\mm}{\mathsf M}
\newcommand{\de}{\mathsf D}
\newcommand{\et}{\mathsf E}
\newcommand{\capu}{\mathcal U}
\newcommand{\noswitch}{\text{no switch in }[0,t]}
\newcommand{\statesword}{states}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{deep}\sffamily\bfseries\LARGE\shorttitle\par}\vspace{4pt}
{\sffamily\large\color{sea}A strict gap between exact and approximate realization\par}
\vspace{3pt}{\small\sffamily Zhonghan Wang\quad\textcolor{sea}{\href{https://orcid.org/0009-0005-0318-3804}{ORCID 0009-0005-0318-3804}}\par}
\end{center}
\vspace{-12.889pt}
\noindent{\color{sea}\rule{\linewidth}{.7pt}}\par
\begingroup\small\noindent
\textbf{Abstract.} How much stationary entropy production is forced by the complete law of a binary signal? We construct a single time-reversal invariant signal generated by an 82-state continuous-time Markov chain. Every finite exact realization dissipates at least \(10^{-179}\) per unit time. Yet finite chains dissipating less than \(1.5\cdot10^{-229}\) approximate this same law in total variation on every bounded time interval. All positive transition rates have positive reverse rates. No common bound on the size or rates of exact competitors is used. Four successive sojourns impose a joint restriction on the dominant decay rates of every exact realization. A different positive expansion of the same interaction permits inexpensive finite truncations. Six no-switch probabilities certify a strictly positive approximation cost. In a family of targets with a fixed realization size this cost has logarithmic scaling exponent three.
\par\endgroup\smallskip
\section{The question and the gap}
A detector records a colour and every time it changes. Two specifications of a hidden machine are natural. One asks it to reproduce the entire stationary record in law. The other allows a positive tolerance on any finite list of bounded-window expectations, with the machine chosen after the list and tolerance are given. Does the second specification recover the first minimum cost when arbitrarily many tests and arbitrarily small tolerances are allowed?

A model \(M=(Q,\pi,h)\) is a stationary irreducible finite continuous-time Markov chain with row generator \(Q\), invariant probability \(\pi\), and a deterministic map \(h\) to \(\{A,B\}\). For \(i\ne j\) we require \(Q_{ij}>0\) exactly when \(Q_{ji}>0\). Reversal fixes every hidden state and uses the left limit at jumps. Write \(P_M\) for the observed path law. With natural logarithms and \(f_{ij}=\pi_i Q_{ij}\), set
\begin{equation}\label{cost}
 \sigma(M)=\sum_{i<j}(f_{ij}-f_{ji})\log\frac{f_{ij}}{f_{ji}},
 \qquad V(P)=\inf_{M:\,P_M=P}\sigma(M).
\end{equation}
Double zeros contribute zero. Equality of laws means equality on every finite interval. This cost is the relative entropy rate of hidden paths against their reversal. We set the Boltzmann constant to one. A heat interpretation requires additional physical hypotheses. All models use the same clock. State count, rates and activity may vary without a common bound.

For continuous \([0,1]\)-valued tests \(u_i\) on finite windows in the Skorokhod \(J_1\) topology, define
\begin{equation}\label{relax}
 W(P)=\sup_{k\ge1,\,u_1,\ldots,u_k,\,\epsilon>0}
  \ \inf_{M:\,\max_{i\le k}|\E_{P_M}u_i-\E_Pu_i|<\epsilon}\sigma(M).
\end{equation}
Neither class of competitors is required to have a reversible output.
\begin{thm}\label{main}
There is a nonconstant, time-reversal invariant binary law \(P=\fix\) with an 82-state realization such that
\begin{equation}\label{mainineq}
 10^{-254}\le W(P)<1.5\cdot10^{-229}<10^{-179}\le V(P)<\infty .
\end{equation}
A single sequence of finite chains converges to \(P\) in total variation on each finite window, with every cost below \(1.5\cdot10^{-229}\). The reference chain and this sequence have reversible outputs and all exit rates in \([1/16,9/8]\).
\end{thm}

The number 82 concerns only a witness. The infimum in \(V\) ranges over \emph{every} finite dimension. No attainment of either infimum is claimed. In particular, even finite lists of bounded measurable window statistics cannot force the exact cost in this example. These statements concern population expectations.

For a finite-chain target, \(W\) equals \(\inf_{P_{M_n}\Rightarrow P}\liminf_n\sigma(M_n)\), with weak convergence on every bounded window. Convergence implies eventual feasibility for each list. Conversely, combine countable convergence-determining classes on integer windows, using separability of the path spaces. Match the first \(n\) tests within \(1/n\) at cost at most \(W+1/n\). Restriction to smaller windows is continuous almost surely at the target, which has no jump at a deterministic time.

\subsection{Where exactness enters}
The detector sees durations, without marks. Two of the hidden visit types explain the mechanism. A long visit is likely to come from a slow marker. Between two such markers, the interaction of two ordinary visits of lengths \(t,s\) is proportional to
\[
 \ee^{-t-s}\big[F(t)G(s)+G(t)F(s)\big].
\]
Each summand has a fast factor \(\ee^{-t}F(t)\) or \(\ee^{-s}F(s)\). For any finite exact realization, a positive leading term prevents both middle visits from being slow when both outer visits are slow. A spectral first moment converts this restriction to a bound on the \emph{number} of fast visits per unit time. The same sum in brackets admits a double Poisson expansion whose coefficients are all at least two. Almost all its constant part can be realized cheaply. Rare corrections can then be truncated, with positive endpoints throughout. The order of quantifiers matters. We fix both parameters of \(P_{N,\xi}\) before increasing the cutoff \(L\).

\subsection{Relation to earlier work}
Waiting-time data can force dissipation even when the observation has no visible arrow of time \cite{skinner,dobrynin}. Aznagulov \cite[Theorems A--C and the paragraph after (C.1)]{az} proves closure at fixed dimension and an observable representation with a positive state price. The unpriced interchange of limits is left open there. Gladden \cite[Eq.~(57), Theorem~5]{gladden} defines both full-law costs and proves divergence of the robust cost along a family of changing laws. His geometric overlap in Eq.~(63) retains the full escape diagonal, as does the matrix below. Theorem~\ref{main} separates two finite costs at one fixed, finitely realizable law.

Nonattainment within the exact class \cite{gao}, bias from a restricted fit to moment data \cite{petkov}, and confidence limits for a sampled or continuously monitored record \cite{cao,blaschke} are separate questions. We use neither a statistical estimator nor a mixing assumption. Our positive representations are explicit since the general phase-type realization problem \cite{ht} alone does not control reciprocal support and endpoint costs.

\section{From a symmetric duration kernel to a stationary chain}\label{sec:ports}

A visit is a maximal interval of constant colour. At a typical switch, \(\Palm\) denotes the law of the visit starting there and its neighbours. Equivalently, count switches in a unit interval with the desired marks and divide the expected count by the switch intensity \(\nu\). The observed path determines this law for duration marks. To count four completed visits one may extend the observation window and take a monotone limit. At a typical time the containing visit is length biased, with the origin uniform inside it. Indeed a visit of duration \(s\) contributes \((s-t)_+\) possible origins to a switch-free interval of length \(t\). Thus, with \(T_1\) the first complete duration,
\begin{equation}\label{palm}
 \nu=(\EV T_1)^{-1},\qquad
 g(t)=\Prob(\noswitch)=\nu\,\EV(T_1-t)_+ .
\end{equation}

\subsection{A realization lemma}
Put \(z=(v,t)\), where \(v\) is a hidden type and \(t>0\). Use counting measure on types and Lebesgue measure on time. Assign a weight \(w(z)>0\) and a nonnegative symmetric kernel
\begin{equation}\label{ports}
 k(z,z')=\sum_e c_e u_e(z)u_{\bar e}(z'),\qquad
 H(z,z')=\sqrt{w(z)}\, k(z,z')\sqrt{w(z')}.
\end{equation}
A port \(e\) is an index with profile \(u_e\ge0\), partner \(\bar e\) under an involution, and weight \(c_e=c_{\bar e}>0\). Each index occurs once, including a self-partner. Assume for now that there are finitely many types and ports, with \(\sqrt w\,u_e\in L^2\). Then \(H\) is a finite-rank square-integrable kernel. Assume that its type graph is connected with a loop, and that each allowed edge is positive at all positive times. Some power therefore has strictly positive kernel. The spectral theorem and the Rayleigh quotient applied to absolute values give a simple dominant eigenvalue \(\la>0\) and a positive eigenfunction \(\phi\) of norm one. The stationary visit chain has density \(\phi^2\) and transition density \(H(z,z')\phi(z')/(\la\phi(z))\).

\begin{lem}\label{lem:lift}
On a single copy of a finite state space, let \(S\) be a stable Metzler matrix (nonnegative off the diagonal). Let nonnegative rows \(Y^e\) and columns \(X^e\) satisfy
\begin{equation}\label{transfer}
 Y^e \ee^{St}X^f=\sum_v w(v,t)u_e(v,t)u_f(v,t),
 \qquad C=\sum_e c_e X^e Y^{\bar e}.
\end{equation}
Suppose the supports of \(Y^e,X^e\) coincide for each \(e\), cover all states, and every port is used on a set of positive measure. Assume reciprocal support inside \(S\) and connectivity of the two copies joined by \(C\). Then the visit chain above, with types forgotten and alternating colours, has a stationary finite realization with exit rates \(-S_{ii}\). Its observed path law is reversal invariant.
\end{lem}

\begin{proof}
Define the resolvent and boundary vectors by
\begin{align}
 R&=(-S)^{-1}=\int_0^\infty \ee^{St}\dd t,
 &a_e&=\int\phi(z)\sqrt{w(z)}u_e(z)\dd z,\notag\\
 r&=\sum_e c_e a_{\bar e} R X^e,
 &l&=\sum_e c_e a_{\bar e}Y^e R .\label{lr}
\end{align}
Both vectors are strictly positive. The eigenfunction equation reads \(\la\phi=\sqrt w\sum_e c_e a_{\bar e}u_e\). Substitution into \eqref{transfer} gives
\begin{equation}\label{identities}
 Y^e r=lX^e=\la a_e,\quad
 l(-S)r=\la^2,\quad
 lr=\la^2\int t\phi(v,t)^2\dd z=\la^2/\nu .
\end{equation}
The middle identity uses \(\sum_e c_e a_e a_{\bar e}=\la\). The last uses \(R^2=\int_0^\infty t\ee^{St}\dd t\). In particular \(Cr=-\la Sr\), \(lC=-\la lS\). For \(D=\diag(r)\) take
\begin{equation}\label{gen}
 Q=\begin{pmatrix}
 D^{-1}SD&D^{-1}CD/\la\\
 D^{-1}CD/\la&D^{-1}SD
 \end{pmatrix},\qquad
 \pi_{A,i}=\pi_{B,i}=\frac{l_i r_i}{2lr}.
\end{equation}
This gives zero row sums, the asserted stationary distribution and reciprocal support. The intensity is \(lCr/(\la lr)=\nu\). Conditional on the arrival colour, the row at a switch is \(l(-S)D/\la^2\). For \(k\) complete durations their joint density is
\begin{equation}\label{density}
 \la^{-k-2} l(-S)\ee^{St_1}C\cdots\ee^{St_k}Cr .
\end{equation}
Expand the inner \(C\)'s. The first row \(l(-S)\) equals \(\sum c_e a_{\bar e}Y^e\), and the last column \(Cr\) equals \(\la\sum c_e a_{\bar e}X^e\). Applying \eqref{transfer} and the eigenfunction equation at both ends gives the sum over types of
\begin{equation}\label{path}
 \la^{1-k}\phi(z_1) H(z_1,z_2)\cdots H(z_{k-1},z_k)\phi(z_k).
\end{equation}
Reversal preserves this density. The initial colour is independent and fair. Length bias of the containing visit is unchanged by reversal, and a uniform position remains uniform on reflection. This proves the assertion for the stationary path.
\end{proof}

\subsection{Paying for a visit}
We will use a realization in which each port belongs to a single type and \(S\) is a direct sum over types. For a given adjacent pair \(z,z'\), the conditional probability of port \(e\) is its summand in \eqref{ports} divided by \(k(z,z')\). Given the duration and both ports, the internal trajectory is weighted by the corresponding term \(Y^e\ee^{St}X^f\). These statements follow by expanding \eqref{density} before summation. In particular the similarity factors cancel along the path.

For arbitrary positive numbers \(s_i\), identical in both copies,
\begin{equation}\label{charge}
 \sigma\le \nu\EV\left[
 \sum_{i\to j\ \mathrm{inside}}\left|\log\frac{s_i S_{ij}}{s_j S_{ji}}\right|
 +\sum_{(i,e)\ \mathrm{ends}}\left|\log\frac{Y_i^e}{s_i X_i^e}\right|\right].
\end{equation}
Indeed, write \eqref{cost} as a directed sum. Splitting switch flows by ports and pairing complementary indices can only increase it by the log-sum inequality. The true node factor is \(l_i/r_i\). Replacing it by \(s_i\) adds a potential difference whose total vanishes by stationarity. The logarithm for a switch is now the difference of the two endpoint logarithms, since the coefficient and \(\la\) cancel. Allocate the absolute charges to their visits and multiply by the visit intensity. Both ends are included.

\section{The fixed target and its finite realization}\label{sec:target}
Take \(N\ge1\) integral and \(0<\xi\le1\). Put
\begin{equation}\label{params}
 m=\tfrac1{16},\quad \gamma=\xi/16,\quad p=\gamma/2,\quad q=2\gamma,\qquad
 \psi_n(t)=\ee^{-\gamma t}(\gamma t)^n/n! .
\end{equation}
Define \(a_n^0=2^{-(n-N)_+}\) and \(b_n^0=3^{(n-N)_+}\). We use the superscript to distinguish coefficients from the boundary integrals in \eqref{lr}. The two profiles have both a positive series and a finite exponential representation,
\begin{equation}\label{FG}
\begin{aligned}
 F(t)&=\sum_{n\ge0}a_n^0\psi_n(t)
 =2^N\ee^{-pt}+\sum_{n<N}(1-2^{N-n})\psi_n(t),\\
 G(t)&=\sum_{n\ge0}b_n^0\psi_n(t)
 =3^{-N}\ee^{qt}+\sum_{n<N}(1-3^{n-N})\psi_n(t).
\end{aligned}
\end{equation}
Thus \(0<F\le1\le G\le\ee^{qt}\), \(F'\le0\) and \(G'\le qG\), by successive differences of the Poisson coefficients. Use the following weights and only the indicated symmetric interactions. The argument in \(k_{\cc\et}\) is the time of the \(\cc\) visit.
\begin{equation}\label{graph}
\begin{array}{c|l}
 v&w_v(t)\\ \hline
 \mm & \ee^{-mt}\\
 \cc & \ee^{-t}\\
 \de & \ee^{-t}(F+4G)\\
 \et & \ee^{-t}(F+4FG)
\end{array}
\qquad
\begin{aligned}
 k_{\mm\cc}=k_{\mm\de}&=1,\\
 k_{\cc\cc}(t,s)&=F(t)G(s)+G(t)F(s),\\
 k_{\cc\et}(t,s)&=G(t).
\end{aligned}
\end{equation}
\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(122,19)
\color{deep}
\put(10,6){\circle{10}}\put(38,6){\circle{10}}\put(79,6){\circle{10}}\put(112,6){\circle{10}}
\put(10,6){\makebox(0,0){\(\de\)}}\put(38,6){\makebox(0,0){\(\mm\)}}\put(79,6){\makebox(0,0){\(\cc\)}}\put(112,6){\makebox(0,0){\(\et\)}}
\color{sea}
\put(15,6){\line(1,0){18}}\put(43,6){\line(1,0){31}}\put(84,6){\line(1,0){23}}
\put(24,9){\makebox(0,0){\small \(1\)}}\put(58,9){\makebox(0,0){\small \(1\)}}\put(98,9){\makebox(0,0){\small \(G(t)\)}}
\qbezier(75.6,9.7)(68,18)(79,18)
\qbezier(79,18)(90,18)(82.4,9.7)
\put(92,16){\makebox(0,0){\small \(k_{\cc\cc}\)}}
\end{picture}
\par\small
\textit{Hidden visit types. Every traversal, including the loop, changes the observed colour.}
\end{center}
The stationary version of \eqref{path} with these weights, alternating colours and length bias defines \(P_{N,\xi}\). Write \(P_N\) when \(\xi\) is fixed. The only visible symbols are \(A,B\).

\subsection{A three-port identity}
Use a marker singleton with \(S=-m\) and unit endpoints. Its port pairs with port \(0\) of the ordinary block. The other pair is \(+,-\). All edge weights are one. On the ordinary block use the profile vectors \((1,F,G)\), \((1,0,0)\), \((0,1,0)\) for types \(\cc,\de,\et\), respectively. In port order \(0,+,-\), the required matrix in \eqref{transfer} is
\begin{equation}\label{matrix}
 D_*(t)=\ee^{-t}
 \begin{pmatrix}
  1+F+4G & F & G\\
  F & F^2+F+4FG & FG\\
  G & FG & G^2
 \end{pmatrix}.
\end{equation}
Write \(H_0=G-(1+F)/4\). Adding the following six terms \(\ee^{-t}h\,zz^\top\) gives all nine entries of \eqref{matrix} exactly.
\begin{equation}\label{six}
\begin{array}{c|cccccc}
 h& F&G&FG&1&F^2&GH_0\\ \hline
 z^\top&(1,1,0)&(2,0,\frac12)&(0,2,\frac12)&(1,0,0)&(0,1,0)&(0,0,1)
\end{array}
\end{equation}

\begin{prop}\label{finite}
The signal \(P_{N,\xi}\) is nonconstant and reversal invariant. It has a finite realization with
\begin{equation}\label{size}
 D_N=2[3(N+1)^2+4(N+1)+2]\quad\text{\statesword},
 \qquad 1/16\le -Q_{ii}\le9/8 .
\end{equation}
\end{prop}
\begin{proof}
We construct positive endpoints for \(F,G,H_0\). In the representation \(\sum s^n u_n\psi_n(t)\) the data are
\[
\begin{array}{c|ccc}
 &s&u_n\ (n<N)&u_{N+j}\ (j\ge0)\\ \hline
 F&1/2&2^n&2^N\\
 G&3&3^{-n}&3^{-N}\\
 H_0&3&3^{-n}/2&3^{-N}(1-3^{-j}/4-6^{-j}/4).
\end{array}
\]
Let \(c=\lim u_n\), \(\tau=6^{-N}/[100(N+2)]\), \(r_0=1-\tau\). A stochastic matrix \(T\) advances from 0 through \(N-1\). At step \(N\) it enters an absorbing state \(\partial\) for the first two rows. For the third row it chooses uniformly between two extra states. They stay put with respective probabilities \(1/(3r_0),1/(6r_0)\) and otherwise enter \(\partial\). For the uniform row \(\mu\), put
\[
 P_0=r_0 T+\tau\one\mu,\qquad \rho_0=\tau\sum_{j\ge0}r_0^j\mu T^j,\qquad
 \eta=1-2(N+2)\tau .
\]
Then \(\rho_0P_0=\rho_0\) and \(\rho_0(\partial^c)\le(N+2)\tau\) by the bound on the mean absorption time. Set \(g_\partial=0,\ g_i=(u_i-c)/(\eta r_0^i)\) for \(i<N\), using the same formula at \(N\) for both extra states. Take
\[
 p_0=\rho_0+\eta(\delta_0-\delta_\partial),\qquad
 v_0=c\one+g-\one\rho_0g,\qquad B=\gamma(sP_0-I).
\]
The row \(p_0\) is strictly positive. Since \(\eta r_0^N\ge1-(3N+4)\tau>1/2\), we have \(\|g\|_\infty\le2\cdot2^N\). The entrywise error of \(v_0\) from the corresponding \(u_i\) (or \(c\) at \(\partial\)) is at most \(8(N+2)\tau 2^N=0.08\cdot3^{-N}\), below the minimum reference value \(3^{-N}/2\). Thus \(v_0>0\).

On rows of sum zero the reset disappears. Hence \(p_0P_0^nv_0=c+\eta r_0^n(\delta_0-\delta_\partial)T^ng=u_n\). For \(H_0\), the surviving deviations after step \(N+j\) are proportional to \(3^{-j},6^{-j}\). Exponentiation gives \(p_0\ee^{Bt}v_0=\sum s^nu_n\psi_n(t)\).

Use tensor products of endpoints and Kronecker sums of the \(B\)'s for products. For the constant use one state with \(B=0\). Subtract the identity in each block for \(\ee^{-t}\), multiplying both endpoints of port \(e\) by its entry in \(z\) from \eqref{six}. Ordinary row sums are at most \(-1+4\gamma\), and exit diagonals lie in \([1-4\gamma,1+2\gamma]\). Each scalar block has connected reciprocal support. The uncoloured graph is connected via the marker and the two paired ordinary ports. The \(FG\) block touches both \(+\) and \(-\), giving a switch between copies of the same state. Thus both colour copies communicate. Lemma~\ref{lem:lift} applies, and \(\nu>0\). The six block sizes are \(N+1,N+1,(N+1)^2,1,(N+1)^2,(N+1)(N+3)\). Adding the marker and duplicating proves \eqref{size}.
\end{proof}

\subsection{Weights of short and long visits}\label{bounds}

We record bounds also used for the truncations below. They hold if \(k_{\cc\cc},k_{\cc\et}\) are replaced by smaller positive functions, \(w_{\de},w_{\et}\) are decreased but kept above or equal to \(5\ee^{-t}\), and the other entries are unchanged. To see the latter lower bound for the target, put \(A_{ij}=a_i^0 b_j^0+b_i^0 a_j^0\). It equals two for \(i,j\le N\) and is at least three otherwise. Indeed the product of the summands is \((3/2)^{(i-N)_++(j-N)_+}\). Use the arithmetic-geometric mean inequality for total excess at least two, and \(3+1/2\) for excess one. In particular \(k_{\cc\cc}\ge2\). The lower bounds on the two weights also follow from \eqref{tails} below.

With \(h(\mm,t)=\ee^{-mt/2}\) and \(h(v,t)=\ee^{-3t/8}\) otherwise, \(H\le10 h\otimes h\) and \(\|h\|_2^2=20\). The block connecting \(\mm\) to the other types has norm \(4\sqrt{1+\int w_{\de}}\) between 8 and 11, since \(4\le\int w_{\de}\le40/7\). Off the marker, the norm is at most \(2\sqrt{4/3}+\sqrt{(4/3)(40/7)}<6\), by bounding the two rank-one terms on \(\cc\cc\) and the off-diagonal pair \(\cc\et,\et\cc\). By the Rayleigh quotient with nonnegative functions and the eigenfunction equation,
\begin{equation}\label{envelope}
 8\le\la\le17,\quad \phi\le 100h,\quad
 \sqrt{w_{\cc}(t)}\phi(\cc,t)\le 2\ee^{-7t/8},\quad
 \phi(v,t)^2\le w_v(t)\quad(v=\de,\et).
\end{equation}
For the third bound, divide the \(\cc\) equation by \(\sqrt{w_{\cc}}\). The four terms are bounded in sum by \((4+\sqrt{4/3}+1+\sqrt{40/7})\ee^{qt}/8\), by Cauchy--Schwarz. For the last bound each leaf has just one neighbour. Also \(\phi(\mm,t)=a_M\ee^{-mt/2}\). Writing \(a=\|\phi_{\mm}\|_2=4a_M\) gives \(8\le\la\le22a+6\), hence \(a_M\ge1/44\).

For the untruncated law the eigenfunction equation gives the following exact density of a complete duration under \(\Palm\),
\begin{equation}\label{visdens}
\begin{split}
 p_N(t)&=a_M^2\ee^{-mt}+\ee^{-t}\,\mathcal L(F(t),G(t)),\\
 \mathcal L(x,y)&=(z_0+z_1 x+z_2 y)^2+z_0^2(x+4y)+z_1^2(x+4xy).
\end{split}
\end{equation}
Here \(z_0=\int\sqrt{w_{\mm}}\phi_{\mm}/\la,\ z_1=\int G\sqrt{w_{\cc}}\phi_{\cc}/\la\), and \(z_2=(\int F\sqrt{w_{\cc}}\phi_{\cc}+\int\sqrt{w_{\et}}\phi_{\et})/\la\). In particular \(\phi_{\de}=z_0\sqrt{w_{\de}}\), \(\phi_{\et}=z_1\sqrt{w_{\et}}\). These repeated coefficients will matter. All three \(z_i\) are positive and at most one. The bounds on \(F',G'\) give \(p_N'\le-mp_N\). Integrating \(t p_N'(t)\) shows \(\nu\ge m\). By \eqref{size}, \(\nu\le9/8\).

\section{A lower bound for every finite exact realization}\label{sec:exact}

Consider an arbitrary exact realization, with no assumed relation to our hidden types. Split the support graph inside each colour into connected components \(I\). During a complete visit the component is fixed. Write \(S_I\) for its killed generator, including the full diagonal, and let \(\alpha_I=-\max\Re\operatorname{spec} S_I\). Each component has an exit and is internally irreducible. Thus \(\alpha_I>0\) and the leading eigenvalue is real and simple with strictly positive spectral projection. This follows by applying Perron--Frobenius to \(\ee^{S_I t}\) for \(t>0\).

\begin{lem}\label{rect}
Put \(c=1/2,\ b=1+p\). Every positive-probability sequence of four consecutive visit components satisfies
\begin{equation}\label{rectangle}
 \alpha_{I_1}\ge c\quad\lor\quad \alpha_{I_2}\ge b
 \quad\lor\quad \alpha_{I_3}\ge b\quad\lor\quad \alpha_{I_4}\ge c .
\end{equation}
\end{lem}
\begin{proof}
Expand the common density of four complete durations as an exponential polynomial in four separate variables. Path-law equality gives equality of these event densities by the counting argument preceding \eqref{palm}, first almost everywhere, then everywhere by continuity. In the reference realization, an ordinary block at either end has all decay rates of real part at least \(1-4\gamma\ge3/4\), by its row sums. If both ends are markers, both inner visits are ordinary. Their middle switch uses \(+,-\) in either order. The two relevant entries from \(0\) to \(+\) or back are
\[
 D_{0,+}(t)=D_{+,0}(t)=\ee^{-t}F(t)
 =2^N\ee^{-(1+p)t}+\ee^{-(1+\gamma)t}
 \sum_{n<N}(1-2^{N-n})\frac{(\gamma t)^n}{n!}.
\]
Thus one inner variable always has rate \(1+p\) or \(1+\gamma\), both at least \(b\). There is no joint exponent with all four real parts strictly below \((c,b,b,c)\).

In the competitor each reachable component sequence contributes a nonzero nonnegative entrance row, four matrix exponentials separated by nonzero nonnegative switch blocks, and a nonzero nonnegative exit column. Taking the leading projection in each exponential gives a strictly positive coefficient. Every other term has componentwise real decay rates at least as large, with one strict inequality. Among violating sequences choose one minimizing the sum of its four leading rates. Any contribution to the same exponent must come from a sequence with componentwise no larger leading rates. It too violates \eqref{rectangle}, so minimality forces equality in each coordinate. Only its positive leading term can contribute. Complex subleading roots and polynomial factors from Jordan blocks cannot cancel this coefficient. The sum is finite for this competitor, and distinct exponential polynomials are independent by successive one-variable uniqueness. This contradicts the absence of the exponent from the reference density.
\end{proof}

A second way to check the cancellation step is to kill all fast terms before putting the four times equal. For coordinate \(j\) of threshold \(\tau_j\), take the product of \((\partial_{t_j}+a)^k\) over rates \(a\) from either expansion with \(\Re a\ge\tau_j\). Choose \(k\) larger than the polynomial degrees and match conjugate multiplicities. Applying all four products kills the reference density. On a violating leading term, real factors \(a-\alpha_{I_j}\) are positive and conjugate pairs give positive squared moduli. On the diagonal, the surviving terms of smallest total leading rate therefore have a positive sum. This alternative also needs only finiteness of each individual realization.

\subsection{A first moment controls the number of fast visits}

The following comparison holds for any finite competitor with both colours, including approximants. On \(I\) let \(H_I^0\) have diagonal \(Q_{ii}\) and off-diagonal \(\sqrt{Q_{ij}Q_{ji}}\). Write \(z_i'=\sqrt{\pi_i}\), \(g_I(t)=\pi_I\ee^{S_I t}\one\), \(h_I(t)=(z_I')^\top\ee^{H_I^0t}z_I'\). Then
\begin{equation}\label{hell}
 0\le h_I(t)\le g_I(t),\qquad
 0\le g(t)-\sum_I h_I(t)\le t\sigma/2 .
\end{equation}
On paths staying in \(I\), take the geometric mean of forward and reversed path weights. The waiting factors agree, the two endpoints give the square roots of their stationary masses, and each jump gives the geometric mean rate. Integration yields \(h_I\). The arithmetic mean integrates to \(g_I\) since this event is reversal invariant. Their difference is nonnegative pointwise before integration. On all hidden paths, the relative entropy against reversal is \(t\sigma\), by summing the stationary log flow ratios over jumps. Jensen's inequality bounds the total arithmetic minus geometric mass by \(1-\ee^{-t\sigma/2}\).

The smallest eigenvalue of \(-H_I^0\) is at least \(\alpha_I\), by comparing the large-time decay in \eqref{hell} with positive leading coefficients. Let \(\rho_I\) be the spectral measure of \(-H_I^0\) at \(z_I'\), and \(\nu_I\) the stationary rate of leaving \(I\) by a colour change. Direct expansion of the quadratic form gives
\begin{equation}\label{moment}
\begin{aligned}
 h_I(t)&=\int \ee^{-xt}\dd\rho_I(x),\qquad \supp\rho_I\subset[\alpha_I,\infty),\\
 \int x\dd\rho_I(x)&=\nu_I+\sum_{\{i,j\}\subset I}
                   \big(\sqrt{f_{ij}}-\sqrt{f_{ji}}\big)^2 .
\end{aligned}
\end{equation}
The sum \(\rho=\sum_I\rho_I\) is a probability. Since \((s-u)\log(s/u)\ge4(\sqrt s-\sqrt u)^2\), we have
\begin{equation}\label{tail}
 \nu\le\int x\dd\rho\le\nu+\sigma/4,\qquad
 \sum_{\alpha_I\ge b}\nu_I\le\int_{[b,\infty)}x\dd\rho(x).
\end{equation}
A small stationary mass of fast components alone would allow many short visits. The second inequality instead bounds their intensity.

For an exact realization write \(B_N(T)=\Palm(T_1>T,T_4>T)\). For \(T>1\), the marked version of \eqref{palm} gives
\[
 \nu\Palm(T_1>T,\alpha_{I_1}\ge c)
 \le\sum_{\alpha_I\ge c}g_I(T-1)
 \le\ee^{-c(T-1)}+(T-1)\sigma/2 .
\]
The first inequality uses \((s-(T-1))_+\ge1\) for \(s>T\). By stationarity under the visit law, each inner fast position has probability \(\sum_{\alpha_I\ge b}\nu_I/\nu\). Lemma~\ref{rect} and the union bound now yield
\begin{equation}\label{master}
 \nu B_N(T)\le2\ee^{-c(T-1)}+(T-1)\sigma
                 +2\int_{[b,\infty)}x\dd\rho .
\end{equation}

\subsection{A quantitative contradiction at one fixed target}
\begin{prop}\label{lower}
Let \(\theta=2^{-N}\xi^{N+1}\). If \(\theta/\xi^2\le10^{-37}\), then \(V(P_{N,\xi})\ge10^{-19}\xi^2\).
\end{prop}

\begin{proof}
Let \(P_3(y)=\sum_{j=0}^3 c_j y^j\) interpolate the value and derivative of \(-\log y\) at \(a=\ee^{-m}\), \(d=\ee^{-1}\). The nodes are more than \(1/2\) apart. Each linear Lagrange basis has coefficient norm at most 4 in \(\ell^1\). In the two Hermite terms at \(a\), its square is multiplied by \(1-2(y-a)/(a-d)\) or \(y-a\), whose coefficient norms are at most 9 and 2. Values are bounded by 1 and derivative magnitudes by 3. Thus \(\sum|c_j|\le2(9+3\cdot2)4^2=480\). The fourth derivative \(6/y^4\) gives the Hermite remainder bound
\[
 f(x)=x-P_3(\ee^{-x})\ge\tfrac14(\ee^{-x}-a)^2(\ee^{-x}-d)^2
 \quad(x\ge0),\qquad f(x)\ge10^{-6}\xi^2x\quad(x\ge b).
\]
For the last bound the two distances are at least \(1/2,\xi/100\) on \([b,2]\), since \(1-\ee^{-\xi/32}\ge\xi(1-\ee^{-1/32})\). On \([2,1000]\) use \(1/2,1/5\), and for \(x>1000\) use \(f(x)\ge x-480\). Integrating and using \eqref{hell} and \eqref{tail} gives
\begin{equation}\label{hermite}
 \int_{[b,\infty)}x\dd\rho
 \le10^6\xi^{-2}\left(\left|\nu-\sum_{j=0}^3c_jg(j)\right|+10^3\sigma\right).
\end{equation}
Indeed the coefficient of the error from the moment and transform is at most \(1/4+\sum j|c_j|/2\le721\).

Freeze the coefficients in \eqref{visdens} and replace only \(F,G\) by 1, giving an unnormalized \(\widetilde p\). Put \(\beta=7/8\). Expanding the square and using \(|1-F|+|G-1|\le\sum_{n>N}(1+3^n)\psi_n\) shows
\begin{equation}\label{freezing}
 \int_0^\infty (1+t)|p_N-\widetilde p|\dd t
 \le10^6\sum_{n>N}(1+3^n)
 \int_0^\infty (1+t)\ee^{-\beta t}\psi_n(t)\dd t
 \le10^9\theta .
\end{equation}
For the first bound, the derivatives of \(\mathcal L\) between \((1,1)\) and \((F,G)\) are bounded by \(10^6\ee^{qt}\) directly from \eqref{visdens}. The last integral is at most \(6(n+1)(\xi/14)^n\), and \((3\xi/14)^n\le\theta(3/7)^n\) for \(n>N\). On either exponential of rate \(r=m,1\) the functional with integrand \(1-\sum c_j(t-j)_+\) vanishes, since its integral against \(\ee^{-rt}\) is \(1/r-P_3(\ee^{-r})/r^2\). Apply it to \(p_N-\widetilde p\) and use \eqref{palm}, \(\nu\le9/8\), to get
\[
 \left|\nu-\sum_{j=0}^3c_jg(j)\right|\le10^{20}\theta .
\]

Conversely, keep just the \(\mm,\cc,\cc,\mm\) term in \eqref{path}. Using \(k_{\cc\cc}\ge2\), integrate the two inner factors \(\ee^{-t}\) over the positive line and both outer factors \(\ee^{-mt}\) over \((T,\infty)\). Then
\begin{equation}\label{outer}
 \nu B_N(T)\ge 2\nu a_M^2\la^{-3}m^{-2}\ee^{-2mT}
 \ge 10^{-6}\ee^{-T/8},
\end{equation}
since \(32/(44^2\cdot17^3)>10^{-6}\). If \(\sigma\le10^{-19}\xi^2\), equations \eqref{master}, \eqref{hermite} and \eqref{outer} at \(T=50\) would imply
\[
 10^{-6}\ee^{-25/4}
 \le 2\ee^{-49/2}+49\cdot10^{-19}
        +2\cdot10^6(10^{-17}+10^{-16}).
\]
The left side exceeds \(1.9304\cdot10^{-9}\) and the right side is below \(2.6580\cdot10^{-10}\). This is impossible.
\end{proof}

\section{Finite approximants to the same law}\label{sec:approx}

Fix \(N,\xi\) from now on. For each \(L\ge N\) we construct a finite chain. A raw Poisson term can vanish at the origin, which would destroy equality of entrance and exit supports. The next step pays for small strictly positive constants at both endpoints.

\subsection{A positive expansion with strictly positive endpoints}
\[
 \epsilon_{ij}=2^{-12}\theta(\xi/32)^{i+j},\qquad
 \epsilon_i=\epsilon_{i0},\qquad D_{ij}=A_{ij}-2+\theta\ge\theta .
\]
On \(0\le i,j\le L\) solve \(d+\mathcal R d=D\), where all sums range over this square and
\[
 (\mathcal R d)_{ij}=\sum_v\epsilon_{iv}d_{iv}
     +\sum_u\epsilon_{uj}d_{uj}+\sum_{u,v}\epsilon_{uv}^2d_{uv}.
\]
Write \(a=2^{-12}\). Geometric summation, using \(D_{ij}\le3\cdot3^{i+j}\), gives
\[
 \|\mathcal R\|_\infty\le\frac{2a}{1-1/32}+\frac{a^2}{(1-1/1024)^2},\qquad
 \frac{\|\mathcal R D\|_\infty}{\theta}\le
 3\left(\frac{2a}{1-3/32}+\frac{a^2}{(1-3/1024)^2}\right).
\]
These bounds imply \(\|d-D\|_\infty<\theta/500\) by solving for the difference. The solution is symmetric and satisfies
\begin{equation}\label{dij}
 0<d_{ij}\le4\cdot3^{i+j}
 \big(\theta+\one_{\max(i,j)>N}\big).
\end{equation}
Set
\begin{equation}\label{trunc}
\begin{aligned}
 k_{\cc\cc}^{L}(t,s)&=2-\theta+
 \sum_{i,j=0}^L d_{ij}(\psi_i(t)+\epsilon_{ij})(\psi_j(s)+\epsilon_{ij}),\\
 k_{\cc\et}^{L}(t,s)&=c_G+\sum_{N<i\le L}(b_i^0-1)(\psi_i(t)+\epsilon_i),\\
 c_G&=1-\sum_{N<i\le L}(b_i^0-1)\epsilon_i>1/2 .
\end{aligned}
\end{equation}
To check the first line use \(\sum_i\psi_i=1\) separately in both variables. Inside the square the coefficient of \(\psi_i(t)\psi_j(s)\) is \(2-\theta+d_{ij}+(\mathcal R d)_{ij}=A_{ij}\). Outside, extend \(d\) by zero. The remaining correction \(\mathcal R d\) is bounded by the same estimate on \(\mathcal R D+\mathcal R(d-D)\), hence is smaller than \(\theta\). This proves domination by the target and pointwise convergence by the positive series. The coefficients need not be monotone in \(L\).

For \(\psi_k^{(\kappa)}(t)=\ee^{-\kappa t}(\kappa t)^k/k!\), the two leaf weights expand as
\begin{equation}\label{tails}
\begin{aligned}
 \ee^t w_{\de}(t)&=5+\sum_{i>N}(a_i^0+4b_i^0-5)\psi_i(t),\\
 \ee^t w_{\et}(t)&=5+\sum_{\max(i,j)>N}
 H_{ij}\binom{i+j}{i}2^{-i-j}\psi_{i+j}^{(2\gamma)}(t),\\
 H_{ij}&=(a_i^0+a_j^0)/2+2 A_{ij}-5 .
\end{aligned}
\end{equation}
The last expression comes from symmetrizing the product of two Poisson series. All displayed tail coefficients are positive and at most \(6\cdot3^{i+j}\), with \(j=0\) for one index. Keep indices at most \(L\), replace each retained Poisson function by itself plus \(\epsilon_i\) or \(\epsilon_{ij}\), and subtract the added constants from 5. The subtraction is at most \(6a\theta/(1-3/32)^2<1\). The net weights still dominate \(5\ee^{-t}\). Keep both marker edges unchanged.

In \eqref{trunc}, pair the ordered ports \((i,j)\) and \((j,i)\), counting a diagonal term once. The \(\cc\) profiles of the nonconstant ports are \(\psi_i+\epsilon_{ij}\) or \(\psi_i+\epsilon_i\). All other nonzero profiles are one on their respective types.

\subsection{One Poisson term with reciprocal support}
\begin{lem}\label{count}
For \(k\ge0\), \(0<d<1/2\), there exist a positive stochastic matrix \(P_0\) on \(k+2\) states, invariant row \(\rho_0\), positive probability row \(p_0\) and positive column \(v_0\) such that
\begin{equation}\label{step}
 p_0P_0^n v_0=d+\one_{\{n=k\}},\qquad
 \rho_0 v_0=d,\qquad
 p_0\ee^{\kappa(P_0-I)t}v_0=d+\psi_k^{(\kappa)}(t).
\end{equation}
\end{lem}
\begin{proof}
The deterministic transition \(T\) counts down from \(k\) to 0 and then stays at \(\partial\). With uniform \(\mu\) set
\[
 \tau=\frac{d}{16(k+1)},\quad r_0=1-\tau,\quad
 P_0=r_0T+\tau\one\mu,\qquad \rho_0=\tau\sum_{n\ge0}r_0^n\mu T^n .
\]
\[
 p_0=\rho_0+\tfrac34(\delta_k-\delta_\partial),\qquad
 v_0=d\one+\frac4{3r_0^k}\big(\delta_0^\top-\rho_0(0)\one\big).
\]
The mass off \(\partial\) is at most \((k+1)\tau=d/16\). Every entry of \(P_0,\rho_0,p_0\) is at least \(d/[16(k+1)(k+2)]\), and \(d/2\le v_0\le2\) since \(r_0^k\ge1-d/16\). The zero-sum displacement in \(p_0\) evolves by \(r_0^n T^n\) and reaches 0 exactly at step \(k\), including the case \(k=0\). This gives the discrete identity. Poisson summation proves the last equality.
\end{proof}

\subsection{All pairs of endpoints on one block}
The marker is unchanged. For each of \(\de,\et\), use a direct sum. Its remaining constant \(c\) is a singleton with \(S=-1,Y=c,X=1\). A correction \(c'(\psi_k^{(\kappa)}+d)\) uses \(S=L_0-I,\ L_0=\kappa(P_0-I),\ Y=c'p_0,\ X=v_0\) from Lemma~\ref{count}, with \(d=\epsilon_i\) or \(\epsilon_{ij}\). Repeat these endpoints for every port of that type.

For \(\cc\) we need every product \(\ee^{-t}u_e(t)u_f(t)\) simultaneously. Let \(L_*\) be the direct sum of a singleton and one generator \(L_0\) per nonconstant port \(e\) of \(\cc\). For \(u_e=\psi_i+\epsilon_e\) use \(k=i,\ \kappa=\gamma,\ d=\epsilon_e/2\), writing \(\epsilon_e=\epsilon_{ij}\) or \(\epsilon_i\). Give that block mass \(\epsilon_e\) with internal law \(\rho_0\). The remaining mass goes to the singleton, since \(\sum_e\epsilon_e\le 2\cdot2^{-12}\theta(32/31)^2<\theta/100\). Call this invariant row \(\rho_*\). On a nonsingleton put \(v=v_0\), and choose the singleton value so that \(\rho_*v=1\). It lies between 1 and 2 and its logarithm is at most \(2\theta\).

For constant ports take \(p_*=\rho_*\) and for the others set \(p_e=(\epsilon_e/2)\rho_*+p_0^e\), where the second summand is the entrance row supported on the designated block. This row need not have mass one. By \eqref{step}, \(p_e\ee^{L_*t}v=u_e(t)\). With \(D_\rho=\diag(\rho_*)\) and \(L_*^\leftarrow=D_\rho^{-1}L_*^\top D_\rho\), take
\begin{equation}\label{tensor}
\begin{aligned}
 S_{\cc}&=L_*\otimes I+I\otimes L_*^\leftarrow-I,\\
 Y^e&=p_e\otimes(v^\top D_\rho),&
 X^e&=v\otimes(D_\rho^{-1}p_e^\top).
\end{aligned}
\end{equation}
Both endpoints are strictly positive on this block. The second factor of the transfer is \(v^\top D_\rho\ee^{L_*^\leftarrow t}D_\rho^{-1}p_f^\top=p_f\ee^{L_*t}v\). Thus \eqref{transfer} holds. Reading the second coordinate backwards is only a device for evaluating its path weights. Physical reversal fixes all the states in the construction.

Every allowed switch block is strictly positive. The type graph has the \(\cc\) loop and is connected, so the two-copy graph is connected. Internal support is reciprocal. Each coordinate of \eqref{tensor} has exit rate at most \(\gamma\), including the reversed coordinate, and each leaf correction at most \(2\gamma\) before the unit killing rate is added. Lemma~\ref{lem:lift} gives a finite chain \(M_{N,L}\) with reversible output and the same exit bounds as \eqref{size}.

\subsection{Convergence after length bias}\label{conv}
The truncated kernels \(H_L\) converge pointwise to \(H\). The envelope of Section~\ref{bounds} yields Hilbert--Schmidt, hence operator-norm, convergence. Simplicity and isolation of the top eigenvalue give convergence of the positive unit eigenfunctions in \(L^2\). The eigenfunction equations then give pointwise convergence by Cauchy--Schwarz and domination of each kernel row. For every fixed \(k\), the density \eqref{path} is dominated by a constant depending on \(k\) times \(\prod_i h(z_i)^2\), still integrable after multiplication by \(t_1\). Hence the mean and the normalized length-biased joint densities converge, the latter in \(L^1\).

Couple these \(k\) visits and share the initial colour and the uniform position in the first one. On a window of length \(T\), the probability of \(k\) or more switches for either marginal is at most \(9T/(8k)\). Taking \(k\) large and then \(L\) large proves total variation convergence on every fixed window. No convergence of hidden-state spaces is needed.

\section{A cost bound uniform in the cutoff}\label{sec:budget}

\begin{prop}\label{upper}
For \(K=N+10+(N+1)|\log\xi|\) and every \(L\ge N\),
\begin{equation}\label{budget}
 \sigma(M_{N,L})\le \capu:=10^9 K\theta .
\end{equation}
\end{prop}
We prove the bound by keeping the Poisson count of each auxiliary chain. This keeps the dependence on \(|\log\xi|\) linear. Below put \(\delta=\xi/7,\ \beta=7/8,\ h_{ij}=1+i+j,\ U_{ij}=20Kh_{ij}\) and take \(j=0\) for a single index.

\subsection{Endpoint and jump charges}
Use \(s=\rho_*\otimes\rho_*\) in \eqref{tensor}. In a leaf correction of coefficient \(c'\) use \(s=c'\rho_0\), in a constant leaf use its coefficient, and at the marker use 1. In a nonsingleton block, \(k\le i+j,\ d\ge\epsilon_{ij}/2\), so
\[
 |\log d|\le (N+13)\log2+(N+1+i+j)|\log\xi|+(i+j)\log32
 \le K h_{ij}.
\]
By Lemma~\ref{count} the logarithms of entries of \(P_0,\rho_0,p_0,v_0\) have absolute values at most \(2Kh_{ij}\), using \(\log[16(k+1)(k+2)]\le Kh_{ij}\). On internal edges the common rate factor cancels in the ratio. In a leaf the endpoint logarithm is \(\log(p_0/(\rho_0 v_0))\) entry by entry, so \(c'\) cancels too. These charges are each at most \(U_{ij}\). The marker and constant leaves pay zero.

At a nonconstant \(\cc\) port set \(B_e=U_{ij}\), and set \(B_*=0\) at constant ports. Uniformly in \(x\), \(|\log(p_e(x)/\rho_*(x))|\le B_e\). Indeed the ratio is at least \(\epsilon_e/2\), equals that value outside its own block and is at most \(2/(\epsilon_e\min\rho_0)\) inside. For coordinates \(x,y\) the logarithm at one end is
\[
 \log\frac{Y^e_{xy}}{s_{xy}X^e_{xy}}=
 \log\frac{p_e(x)}{\rho_*(x)}-\log\frac{p_e(y)}{\rho_*(y)}
 +\log v(y)-\log v(x).
\]
For each coordinate, read from its own port, assign the cost
\begin{equation}\label{percoord}
 2B_e+U_\ell(2+J_t).
\end{equation}
Here \(\ell\) is the block occupied by the coordinate, fixed throughout the visit, \(U_\ell=U_{ij}\) on that block or \(2\theta\) on the common singleton, and \(J_t\) counts actual jumps in that coordinate. Summing \eqref{percoord} over the two coordinates covers the \(p_e\) ratios for both ports, the \(v\) terms at both ends and the internal jumps. Time reversal of the second coordinate just changes the sign of its internal log ratio. Denote this sum by \(\Bcal\) on \(\cc\), use \(U_{ij}(2+J_t)\) on leaf corrections and zero on the other visits. Equation \eqref{charge} yields \(\sigma\le\nu\EV\Bcal\).

\subsection{The Poisson count bound}
Write \(\mathcal I(f)=\int_0^\infty\ee^{-\beta t}f(t)\dd t\). In Lemma~\ref{count}, generate potential steps at rate \(\kappa\) with transition \(P_0\). If \(M_t\) counts those steps, \(J_t\le M_t\) even with self-transitions. By conditioning on \(M_t\), the exact identity \eqref{step} gives
\begin{equation}\label{poisson}
 \E_{p_0}[(2+M_t)v_0(X_t)]
   =d(2+\kappa t)+(2+k)\psi_k^{(\kappa)}(t).
\end{equation}
From \(\rho_0\) only the first term remains. Since \(\kappa\le\xi/8\), \(\mathcal I(\psi_k^{(\kappa)})=(\kappa/(\beta+\kappa))^k/(\beta+\kappa)\le 2\delta^k\). Consequently
\begin{equation}\label{icz}
\begin{aligned}
 \mathcal I\big(\E_{p_0}[(2+J_t)v_0(X_t)]\big)&\le4(k+1)(\delta^k+d),\\
 \mathcal I\big(\E_{\rho_0}[(2+J_t)v_0(X_t)]\big)&\le3d .
\end{aligned}
\end{equation}

Set \(Z_e(t)=\E_{p_e}[v(X_t)(2B_e+U_\ell(2+J_t))]\), with linear weighting for a row of nonunit mass. The common row \(p_*=\rho_*\) gives
\[
 \mathcal I(Z_*)\le 4\theta/\beta+
  2\sum_{i,j\ge0}3\epsilon_{ij}U_{ij}\le10K\theta .
\]
The singleton uses \(\rho_*(\mathrm{single})v(\mathrm{single})\le1\). At most two blocks use a given pair \(i,j\). For the sum use \(\sum_{s\ge0}(s+1)^2/32^s\le2(32/31)^3\). For another port split its starting row,
\[
 Z_e=2 B_e u_e+(\epsilon_e/2)Z_*+
  U_{ij}\E_{p_0^e}[(2+J_t)v_0(X_t)] .
\]
The three terms after integration are bounded by \(80,5,80\) times \(K h_{ij}^2(\delta^i+\epsilon_e)\), respectively. Hence
\begin{equation}\label{ze}
 \mathcal I(Z_e)\le200K h_{ij}^2(\delta^i+\epsilon_e).
\end{equation}

\subsection{Summing over ports}
Given a \(\cc\) visit of time \(t\) and both ports, the conditional expected charge of the coordinate attached to \(e\) is \(Z_e(t)/u_e(t)\), by \eqref{tensor}. Its marginal density on one side of a visit is
\[
 \frac{\phi(\cc,t)\sqrt{w_{\cc}(t)}}{\la}\,c_e u_e(t)a_{\bar e}.
\]
Thus the potentially small \(u_e\) cancels exactly. By \eqref{envelope}, the opposite integral \(a_{\bar e}\) is at most \(4(\delta^j+\epsilon_e)\) for another nonconstant \(\cc\) port, and at most 4 for a constant profile. Using \(\epsilon_e\le\delta^{i+j}\) in \eqref{ze}, and including both incidence positions, we obtain the following bounds per visit.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Source & Bound on contribution to \(\EV\Bcal\)\\
\midrule
All constant \(\cc\) ports & \(80K\theta\)\\
One ordered \(\cc\cc\) term & \(2000 K h_{ij}^2 d_{ij}\delta^{i+j}\)\\
One nonconstant \(\cc\et\) term, \(\cc\) side & \(2000 K h_{i0}^2 (b_i^0-1)\delta^i\)\\
One leaf correction, coefficient \(c'\) & \(200 K h_{ij}^2 c'\delta^{i+j}\)\\
\bottomrule
\end{tabular}
\end{center}
For the first line the constant edge coefficients sum to at most 4. For the second the numerical factor is bounded by \((2/8)\cdot2\cdot4\cdot200\cdot4=1600\). For the last line the conditional choice of a block is proportional to its duration weight. The denominator cancels against \(w_v\) using \(\phi_v^2/w_v\le1\), leaving \eqref{icz} with \(k=i+j\), and the factor \(4\cdot20\cdot2\).

Multiplying by \(\nu\le9/8\), using \eqref{dij} and \eqref{tails}, and grouping by \(s=i+j\) gives
\begin{equation}\label{sumcost}
 \sigma\le\nu\EV\Bcal
 \le 2\cdot10^4 K\sum_{s\ge0}(s+1)^3(3\delta)^s
          (\theta+\one_{s>N})\le 10^9 K\theta .
\end{equation}
Indeed \( (9/8)(80+5\cdot2000+12\cdot200)<2\cdot10^4\). For \(s>N\), \((3\delta)^s\le\theta(6/7)^s\). Use \(\sum_{s\ge0}(s+1)^3(6/7)^s\le6\cdot7^4\). This proves Proposition~\ref{upper}. Together with Section~\ref{conv} it gives \(W(P_{N,\xi})\le\capu\) without exchanging the two limits.

\section{A strictly positive cost from six windows}\label{sec:six}

The gap \(W<V\) already follows from Propositions~\ref{lower} and \ref{upper} at the chosen parameters. We now give an independent observable lower bound for \(W\). It uses only the probabilities of no colour change on \([0,j]\), \(j=1,\ldots,6\). Their indicators are continuous on binary \(J_1\) path space, since a sufficiently close path agrees after a time change.

\begin{thm}\label{sixwin}
For \(N=2\) and \(0<\gamma=\xi/16\le10^{-20}\),
\begin{equation}\label{exponent}
 10^{-14}\xi^3\le W(P_{2,\xi})
 \le \tfrac{10^9}{4}(12+3|\log\xi|)\xi^3,\qquad
 \lim_{\xi\downarrow0}\frac{\log W(P_{2,\xi})}{\log\xi}=3.
\end{equation}
The lower bound holds for every model matching these six probabilities within \(10^{-10}\gamma^3\) each.
\end{thm}

\begin{proof}
Write \(a=\ee^{-m},\ b_0=\ee^{-1}\). Define a nonnegative polynomial and an observable linear combination by
\begin{equation}\label{qpoly}
 \Qcal(y)=(y-a)^2(y-b_0)^2(y-1/2)^2=\sum_{j=0}^6 q_j y^j,
 \qquad D(g)=\sum_{j=0}^6 q_j g(j).
\end{equation}
The constant \(g(0)=1\) requires no test. For any finite chain, \eqref{hell} implies
\begin{equation}\label{obs}
 D(g)\ge \int\Qcal(\ee^{-x})\dd\rho(x)
              -\tfrac{\sigma}{2}\sum_{j=0}^6 j|q_j|\ge -192\sigma ,
\end{equation}
since \(\sum|q_j|\le2^6\). For a constant output this inequality also holds directly.

\lead{The first nonzero correction.} Write \(u=\gamma t\). In \eqref{FG} the first departures from one occur at index 3. Thus
\begin{align*}
 F&=1-u^3/12+R_F,\quad &|R_F|&\le u^4/8,\qquad &|F-1|&\le u^3/6,\\
 G&=1+u^3/3+R_G, &|R_G|&\le u^4\ee^{2u}, &|G-1|&\le u^3\ee^{2u}/2 .
\end{align*}
Indeed \(1-\ee^{-u}\le u\). The series from index 4 onwards are bounded by \(u^4/24\) and \(9u^4\ee^{2u}/24\), respectively, using \(b_n^0=3^{n-2}\) there. Put \(S_0=z_0+z_1+z_2\). Substitution into \eqref{visdens} gives
\begin{equation}\label{cubic}
\begin{aligned}
 \mathcal L(F,G)&=\mathcal L(1,1)+B u^3+R(u),\\
 12B&=2S_0(4z_2-z_1)+15z_0^2+11z_1^2,\\
 |R(u)|&\le10^6(u^4+u^6)\ee^{4u}.
\end{aligned}
\end{equation}
For the remainder, the linear coefficients at \((1,1)\) are \(2S_0z_1+z_0^2+5z_1^2\) and \(2S_0z_2+4z_0^2+4z_1^2\). The quadratic part is \((z_1\Delta F+z_2\Delta G)^2+4z_1^2\Delta F\Delta G\) with \(\Delta F=F-1,\ \Delta G=G-1\). The preceding bounds and \(z_i\le1\) suffice. Crucially \(z_2\ge z_1\int w_{\et}/\la\ge5z_1/17\) and \(z_0=a_M/(m\la)>1/50\). Hence \(B\ge1/2000\).

\lead{Sign of the observable.} In \eqref{palm} the two constant-coefficient exponentials vanish after applying \(D\). Integrating the cubic against \((t-j)_+\ee^{-t}\) gives \(b_0^j P(j)\), where \(P(j)=j^3+6j^2+18j+24\). Write this polynomial as
\[
 P(j)=j(j-1)(j-2)+9j(j-1)+25j+24.
\]
Since \(\Qcal(b_0)=\Qcal'(b_0)=0\), the last two terms vanish in the sum. Writing \(\Qcal(y)=(y-b_0)^2H_1(y)\) gives \(\Qcal''(b_0)=2H_1(b_0)\) and \(\Qcal'''(b_0)=6H_1'(b_0)\). Consequently
\begin{equation}\label{sign}
\begin{aligned}
 \sum_j q_j b_0^j P(j)
 &= b_0^3\Qcal'''(b_0)+9 b_0^2\Qcal''(b_0)\\
 &= b_0^2\Qcal''(b_0)
 \left(9+\frac{6b_0}{b_0-a}+\frac{6b_0}{b_0-1/2}\right)<-1/400.
\end{aligned}
\end{equation}
Indeed \(1/3<b_0<3/8,\ a-b_0>1/2\). The bracket is below \(-3\), while \(b_0^2\Qcal''(b_0)>2/(9\cdot4\cdot64)\). The third double root \(1/2\) gives the required sign.

The remainder contributes to each \(g(j)\) at most
\[
 \frac98\,10^6\gamma^4\left[5!(4/3)^6+\gamma^2\,7!(4/3)^8\right]
 <2\cdot10^9\gamma^4 ,
\]
by \((t-j)_+\le t\) and \(1-4\gamma\ge3/4\). For the target we get
\[
 D(g)\le-\nu B\gamma^3/400+64\cdot2\cdot10^9\gamma^4
       <-5\cdot10^{-8}\gamma^3.
\]
With the stated tolerances the value is still below \(-4\cdot10^{-8}\gamma^3\). Now \eqref{obs} gives the lower bound because \(4\cdot10^{-8}/(192\cdot16^3)>10^{-14}\). Proposition~\ref{upper} gives the other side of \eqref{exponent}, and logarithms give the limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take \(N=2,\ \xi=10^{-80}\) once and for all. Equation \eqref{size} gives 82 states. We have \(\theta/\xi^2=\xi/4\le10^{-37}\) and \(K=12+240\log10<567\). Proposition~\ref{lower} gives \(V\ge10^{-179}\). Theorem~\ref{sixwin} gives \(W\ge10^{-254}\) and Proposition~\ref{upper} gives \(\capu<1.5\cdot10^{-229}\). The sequence of Section~\ref{sec:approx} with \(L\to\infty\) realizes the required approximation.
\end{proof}

The tolerance in Theorem~\ref{sixwin} is very small. The witness is an inequality for exact expectations, with no claim about the observation time required to estimate them. The asymptotic in \eqref{exponent} determines a power, leaving a possible logarithmic factor. In particular \(W/V=O(\xi(1+|\log\xi|))\) for the family with \(N=2\).

\section{Consequences and scope}\label{sec:scope}

\subsection{General positivity and a second parameter choice}
\begin{prop}\label{positive}
For every \(N\ge2\) and \(0<\xi\le1\), \(W(P_{N,\xi})>0\). In particular
\[
 0<W(P_{1000,1})<10^{-289}<10^{-19}\le V(P_{1000,1}).
\]
\end{prop}
\begin{proof}
If \(W=0\), choose an approximating sequence with \(\sigma\to0\). The no-switch probabilities converge on each interval. By \eqref{hell}, the Laplace transforms of the probability measures \(\rho\) converge to \(g\). They are tight, since \(\rho([R,\infty))\le(1-\int\ee^{-x/R}\dd\rho)/(1-\ee^{-1})\) and \(g\) is continuous at zero with \(g(0)=1\). Thus \(g\) is a Laplace transform. Differentiating the limit for \(t>0\) shows that \(p_N=g''/\nu\) is a transform of a positive measure \(\omega\). No convergence of switch intensities is assumed.

Taking \(t\downarrow0\) shows \(\omega\) is finite. From \eqref{visdens}, \(\ee^{mt}p_N(t)\to a_M^2\) as \(t\to\infty\), since the rest decays at rate at least \(1-2q>m\). Hence \(\omega\) has no mass below \(m\) and mass \(a_M^2\) at \(m\). Remove this atom. By \eqref{FG}, \(F,G=1+O(t^{N+1})\) near zero. The remaining transform agrees with \(\mathcal L(1,1)\ee^{-t}\) through its second derivative at zero. By monotone convergence of the differentiated integrals, the zeroth, first and second moments all equal \(\mathcal L(1,1)\). The integral of \((x-1)^2\) is zero, forcing concentration at 1. But \(\mathcal L(F(t),G(t))\ge z_2^2G(t)^2\to\infty\). This contradiction proves positivity. The numerical bounds follow from \eqref{budget} with \(K=1010,\theta=2^{-1000}\), and Proposition~\ref{lower}.
\end{proof}

For any fixed \(0<\xi\le1\), letting \(N\to\infty\) in Propositions~\ref{lower} and \ref{upper} gives \(W(P_{N,\xi})\to0\) and \(\liminf_N V(P_{N,\xi})\ge10^{-19}\xi^2\). This family limit is distinct from the approximation of any one member.

The absolute scale of the gap depends on the clock. For \(r>0\), let \(P^{(r)}\) be the law of \(t\mapsto X(rt)\) for a signal \(X\) of law \(P\). The map \(Q\mapsto rQ\) is a bijection of exact competitors, and time rescaling preserves local weak convergence in both directions. Thus \(V(P^{(r)})=rV(P)\) and \(W(P^{(r)})=rW(P)\). For any such comparison both classes must use the same clock.

\subsection{The order of limits for the state price}
Let \(d_j\) be the sum, over the first \(j\) tests in a countable convergence-determining family, of the absolute differences in expectation weighted by \(2^{-i}\). With \(|M|\) the number of states, put
\[
 B_{\kappa,\ell,j}(P)=\inf_M\big(\sigma(M)+\kappa|M|+\ell d_j(P,P_M)\big)
 \quad(\kappa\ge0,\ \ell>0).
\]
For either numerical target,
\begin{equation}\label{exchange}
 \sup_{\ell,j}\lim_{\kappa\downarrow0}B_{\kappa,\ell,j}(P)
 =W(P)<V(P)=
 \lim_{\kappa\downarrow0}\sup_{\ell,j}B_{\kappa,\ell,j}(P).
\end{equation}
At fixed \(\ell,j\) each competitor is finite, so the first limit removes the price. The resulting supremum is \(W\). An approximating sequence gives one inequality. For the other use near minimizers with \(\ell=j\to\infty\). An exact reference bounds the penalty, forcing each test error to zero. For the right side the same argument at fixed \(\kappa>0\) bounds the state count as well. Fixed-dimensional closure \cite[Theorems A and B]{az}, proved in the form needed here in Appendix~\ref{closure}, gives the exact priced infimum. Let the price decrease to zero, using finiteness of each exact competitor. This proves \eqref{exchange}. In particular, the sizes of any approximants with costs bounded strictly below \(V\) must tend to infinity.

\subsection{Discrete and randomly sampled observations}
For a finite stationary irreducible reciprocal discrete chain with transition \(T\), let \(V_d,W_d\) use respectively equality and convergence of finite word probabilities, with cost per step \(\sum_{ij}\pi_i T_{ij}\log(\pi_iT_{ij}/(\pi_jT_{ji}))\). Take a reference and its approximants and form \(T=I+Q/3\). The self-loop probabilities are in \([5/8,47/48]\). For the resulting word law,
\begin{equation}\label{discrete}
 0<W(P)\le 3W_d\le\capu<V(P)\le3V_d .
\end{equation}
Indeed run a discrete chain at the ticks of an independent rate-three Poisson process. Its generator is \(3(T-I)\) and its cost rate is three times the step cost. For a word law \(F_*\), the joint letter probability at time gaps \(t_1,\ldots,t_k\), multiplied by \(\exp(3\sum_i t_i)\), is the entire function
\[
 \sum_{n_1,\ldots,n_k\ge0}
 F_*[a_0,a_1,\ldots,a_k\,\vert\,n_1,\ldots,n_k]\,
 \prod_{i=1}^k\frac{(3t_i)^{n_i}}{n_i!},
\]
where the vertical bar specifies step gaps. The coefficient for \(n_i=1\) throughout recovers the consecutive word probability after division by \(3^k\). Poissonization is injective and commutes with reversal. A diagonal subsequence over words and dominated convergence in the series imply that convergence to this continuous-time law forces word convergence for these uniformized chains. Conversely, common Poisson times and a tail bound on the tick count give local total variation convergence from word convergence. This proves \eqref{discrete}, including under the stated self-loop restriction. Uniformization differs from sampling at deterministic intervals.

Now sample a continuous chain after independent identically distributed positive finite gaps \(T\), independent of the chain. Retain only the labels. Write \(\mathcal S(P)\) for their word law. Let \(V_{\rm obs}\) use finite word lists and positive tolerances, and \(V_{\rm samp,ex}\) require the full sampled law, both with continuous-time costs in the sampling setting of \cite{cao}. If \(F_*(z)=\E\ee^{-zT}\) is injective on \(\Re z>0\), as for exponential gaps, then
\begin{equation}\label{sample}
 V_{\rm obs}(\mathcal S(P))\le W(P)<V(P)=V_{\rm samp,ex}(\mathcal S(P)).
\end{equation}
The first inequality, which does not require injectivity, follows by conditioning on finitely many gaps and using bounded convergence at continuity times. For the last equality we include the sampling identification argument of Cao and Xiao \cite{cao}. Write \(R=F_*(-Q)\). Every nonzero spectral point of \(-Q\) is in the open right half-plane and zero is semisimple. The interior image has modulus less than one and excludes zero. Otherwise the local inverse at zero would contradict \(F_*(x)\to0\) as real \(x\to\infty\). For any two candidate chains use their combined finite spectral images. Hermite interpolation of \(\exp(-t F_*^{-1}(z))\), matching the largest required Jordan orders at each interior image and imposing \(p_t(1)=1,\ p_t(0)=0\), gives the same polynomial satisfying \(\ee^{Qt}=p_t(R)\) on both chains. The word law determines all joint probabilities at positive integer step gaps by marginalization. Substitution of these polynomials recovers every positive real time gap between successive label projections. Thus equality of sampled laws implies equality of path laws. No finite mean gap is needed.

\section*{Discussion}
The obstruction compares a joint tail identity with a bound on visit intensity. Neither the observed arrow of time nor a bound on the microscopic time scale distinguishes the two tasks here. The same example has bounded exit rates on the constructive side, inexpensive exact realization with countably many states, and uniformly small stationary state entropy along the approximation. Which additional compactness conditions restore equality without imposing a hard dimension bound remains open for this construction. The estimates below quantify what a finite truncation achieves and specify the role of finiteness.

\appendix
\section{Window error and sufficient state count}\label{rate}
With total variation equal to one half of the \(L^1\) distance for densities, for \(L\ge N\) and \(T\ge0\) we have
\begin{equation}\label{tv}
 d_{\TV}\big(P_{M_{N,L}}|_{[0,T]},P_{N,\xi}|_{[0,T]}\big)
 \le 10^8(1+T)2^{-L},\qquad |M_{N,L}|\le100(L+2)^6 .
\end{equation}
Write \(r_L=2^{-L}\). On an omitted index \(n>L\) insert \(r_L2^n\ge1\) and use \(\sum_n a^n\psi_n(t)=\ee^{(a-1)\gamma t}\). Let \(\Delta\) denote the target minus its truncation. From \eqref{trunc}--\eqref{tails},
\[
\begin{aligned}
 0\le\Delta k_{\cc\cc}&\le2r_L\ee^{5\gamma(t+s)},&
 0\le\Delta k_{\cc\et}&\le r_L\ee^{5\gamma t},\\
 0\le\ee^t\Delta w_{\de}&\le5r_L\ee^{5\gamma t},&
 0\le\ee^t\Delta w_{\et}&\le12r_L\ee^{7\gamma t}.
\end{aligned}
\]
For \(\cc\cc\) insert \(r_L2^{i+j}\) on the complement of the square. For \(\et\) return to \(\psi_i(t)\psi_j(t)\) and use \(r_L2^i\) or \(r_L2^j\) on the offending side. Both truncated leaf weights are at least \(5\ee^{-t}\), so their square roots differ from the target by at most \(12r_L\ee^{-t/16}\). Put \(h_*(\mm,t)=\ee^{-mt/2}\), \(h_*(v,t)=\ee^{-t/16}\) otherwise. Then
\[
 |\Delta H|\le20r_L h_*\otimes h_*,\qquad
 \|h_*\|_2^2=40,\qquad \|\Delta H\|_{\HS}\le800r_L .
\]

Restricting \(H\) to the codimension-one subspace with marker component orthogonal to \(\ee^{-mt/2}\) gives Rayleigh quotient at most 6. Hence the second largest eigenvalue is at most 6. Since \(\la_L\ge8\), projecting \((\la_L-H)\phi_L=(H_L-H)\phi_L\) onto \(\phi^\perp\) bounds that component by \(400r_L\). The scalar product of the unit eigenfunctions is positive. Consequently \(\|\phi-\phi_L\|_2\le800r_L\) and \(|\la-\la_L|\le800r_L\).

Write \(\mu=\phi^2\) and \(J(z,z')=\phi(z)H(z,z')\phi(z')/\la\). Cauchy--Schwarz, \(\|t\phi\|_2,\|t\phi_L\|_2\le10^4\) from \eqref{envelope}, and successive replacement of the two functions, kernel and denominator yield
\[
 \|\Delta\mu\|_1\le1600r_L,\qquad
 \|\Delta J\|_1\le10^4r_L,\qquad
 \int t|\Delta\mu|\dd z\le2\cdot10^7r_L .
\]
Couple the two normalized length-biased initial visits. Their total variation distance is at most \(\nu\int t|\Delta\mu|\dd z\). On agreement share the initial colour and position, then maximally couple the next-visit distributions at each common visit \(z\). Their mismatch probability \(D(z)\) satisfies \(2\int D\dd\mu\le\|\Delta J\|_1+\|\Delta\mu\|_1\). The expected sum of \(D(z)\) over all visit ends in the target window is \(\nu T\int D\dd\mu\) by stationary intensity, including ends after any first mismatch. Summing the two error bounds with \(\nu\le9/8\) gives \eqref{tv}. Each auxiliary coordinate uses at most \(2(L+2)^3\) states. Each leaf needs at most \(1+(L+1)^2(2L+2)\). Taking the product for \(\cc\), adding the marker and leaves, then duplicating gives the stated sufficient size.

\section{Countably many states and stationary state entropy}\label{countable}
Allow at most countably many hidden states with total exit rates bounded by \(9/8\), keeping all other requirements. Write \(V_c\) for the corresponding exact infimum. For either numerical target,
\begin{equation}\label{infinite}
 W(P)\le V_c(P)\le\capu<V(P).
\end{equation}

\lead{Finite approximation of any such chain.} Retain more and more individual states and merge the rest by colour. Sum stationary masses and interclass flows, then divide each outgoing flow by its class mass. This preserves stationarity, irreducibility, the exit bound and reciprocal support. Log-sum implies that the cost cannot increase. Until the merged tail is entered one can couple the two paths exactly. If its stationary mass is \(\eta\), the mismatch probability on \([0,T]\) is at most \(\eta(1+9T/8)\), since total inflow equals outflow. This proves the first inequality.

\lead{Realizing the series.} On the full quadrant solve \(u=-\mathcal R D-\mathcal R u\) on bounded arrays and put \(d=D+u\). The same geometric estimates apply although \(D\) is unbounded. Now \eqref{trunc}--\eqref{tails} without cutoffs give the original kernel exactly. The construction of Section~\ref{sec:approx} gives a countable direct sum of finite stable blocks inside each colour. Use \eqref{lr} block by block. All series entering \eqref{identities} for the boundary vectors are nonnegative, so Tonelli's theorem applies. Every \(a_e\) is positive and finite, and \(Y^er=lX^e=\la a_e\) with covering endpoint supports implies that all coordinates of \(l,r\) are positive and finite. Since \(lr=\la^2/\nu<\infty\), \eqref{gen} defines a probability and a conservative generator. In particular \(Cr=-\la Sr\) gives finite row sums before the similarity transform, weighted by \(r\).

Connectivity follows from positive endpoints on each allowed pair of types. The uniform exit bound ensures nonexplosion and that the stationary equations give an invariant probability, for example by uniformization. The switch intensity is again \(\nu\), and the nonnegative expansion \eqref{density}--\eqref{path} is valid by Tonelli. This realizes the target, independently of convergence of the finite chains.

\lead{Justifying the potential change.} All absolute charge bounds in \eqref{sumcost} are summable. Normalize the directed split jump flows by their total intensity to a probability \(p\), and reverse each edge and port to obtain \(p^R\). The endpoint marginals of \(p\) coincide. Write \(\log(p/p^R)=a_{ije}+u_i-u_j\), where \(a_{ije}\) is the signed log ratio with the chosen \(s\) in \eqref{charge}. It is absolutely integrable. The negative part of the left side has expectation at most \(1/\ee\) by \(-x\log x\le1/\ee\), weighted by \(p^R\). Thus \((u_i-u_j)_-\) is integrable. Clip both potentials to \([-n,n]\). The two parts of their difference have equal integrals and increase pointwise to the corresponding parts of the unclipped difference. Monotone convergence gives absolute integrability and mean zero. Hence \eqref{charge} and \eqref{sumcost} remain valid. This proves \eqref{infinite}.

\lead{A small state entropy.} Both the countable construction and every truncation for the two examples have \(-\sum_x\pi_x\log\pi_x<\log9\). Assign level \(Z=0\) to the marker, two constant leaves and the pair of common singletons for \(\cc\), in each colour. There are eight such states. Otherwise take \(Z=1+\max(i+j)\) over the occupied nonconstant modules. This level is unchanged during a visit.

For this estimate alone replace \(U_{ij}\), including its occurrences in \(B_e\), by \(20Kh_{ij}^2\). Keep the singleton charge unchanged. The resulting \(\widehat{\Bcal}\) dominates \(Z^2\) on every visit. In the proof of \eqref{ze}, \(\mathcal I(\widehat Z_*)\le10K\theta\) still holds since
\[
 4/\beta+120\cdot 2^{-12}\sum_{s\ge0}(s+1)^3/32^s
 \le 4/\beta+120\cdot 2^{-12}\cdot6(32/31)^4<10.
\]
Every other estimate from \eqref{ze} to \eqref{sumcost} picks up at most one factor \(h_{ij}\). Thus
\[
 \nu\EV Z^2\le\nu\EV\widehat{\Bcal}
 \le4\cdot10^4 K\theta\sum_{s\ge0}(s+1)^4(6/7)^s
 \le 4\cdot10^4 K\theta\,4!\,7^5<100\capu .
\]
By \eqref{envelope}, \(\EV T_1^2<10^8\). Length bias now gives
\[
 \E_\pi Z=\nu\EV(T_1 Z)\le\sqrt{\nu\,10^8\,100\capu}<10^{-100}.
\]
At level \(h\ge1\), each coordinate has at most \(2(h+1)^2\) possible blocks of size at most \(h+1\), including the singleton. The leaf blocks have the same size bound. Even with both colours the level has at most \(100(h+1)^6\) states. Since \(h+1\le2^h\), the normalizer for weights \(\ee^{-40Z}\) is at most \(8+100/(2^{34}-1)<8.001\). The cross-entropy bound gives entropy at most \(\log(8.001)+40\E_\pi Z<\log9\). For \(\fix\), imposing a stationary state entropy cap of \(\log82\) preserves the strict gap, since the exact reference also meets that cap.

\section{Closure at a fixed state budget}\label{closure}
We give the argument used in \eqref{exchange} for completeness. Suppose observations of models with at most \(d\) states converge locally weakly to an ergodic finite-chain observation, and costs have finite lower limit \(C_0\). Select a subsequence attaining this limit with fixed dimension and readout. Further extract convergence of the stationary rows to \(\pi\) and of \(\ee^{tQ_n}\) to \(T_t\) for every positive rational \(t\). The support of \(\pi\) is closed for these matrices. Restrict to it. The limits form a stationary stochastic semigroup and give all target joint probabilities at rational times, by continuity of the evaluations almost surely. Projecting the relative entropy of a stationary path against its reversal to its endpoints and using lower semicontinuity yields
\begin{equation}\label{kl}
 D_{\rm KL}\big((\pi_iT_t(i,j))_{ij}\,\Vert\,(\pi_jT_t(j,i))_{ij}\big)\le t C_0 .
\end{equation}

A discontinuity at zero is possible. All \(T_t\) have a common range \(R\) and kernel \(K_0\), which are complementary. Indeed two rational times are integer multiples of a common step with both exponents at least \(d\), where ranges and kernels of powers have stabilized. On \(R\) each matrix is invertible, is a contraction for the supremum norm and has positive determinant \(\det(T_1|_R)^t\), by subdivision. Any cluster limit at zero therefore maps the unit ball in \(R\) onto itself by volume preservation. It permutes the finitely many vertices. Let \(r\) be the factorial of their number. Along any sequence tending to zero extract a limit for \(T_{t/r}\) and take its \(r\)-th power. This forces every cluster limit of \(T_t\) to be the same stochastic projection \(E\) onto \(R\) along \(K_0\).

The positive invariant row rules out transient states of \(E\). In each closed class its rows equal the class equilibrium by idempotence. The target probability of different labels at times zero and \(t\) tends to zero, so every class is monochromatic. As \(T_t=ET_tE\), compressing to these classes preserves all label probabilities and gives a semigroup \(U_t\) tending to the identity. The semigroup property extends it continuously to real times. It has a finite generator \(B\). Indeed for small \(a>0\), \(A=\int_0^a U_s\dd s\) is invertible and \((U_h-I)A/h\to U_a-I\), giving the derivative and \(U_t=\ee^{tB}\).

Compression preserves the bound \eqref{kl} by log-sum. Group opposite directions, divide by \(t\), and let \(t\downarrow0\). Each unordered pair contributes nonnegatively. A one-way generator edge would give infinity, and each reciprocal pair gives its term in \eqref{cost}. The cost is at most \(C_0\). Rational-time laws determine the observed path law. By ergodicity each positive-mass closed class of \(B\) has this same observation law. Choosing one of least cost gives an irreducible exact realization with at most \(d\) states and cost at most \(C_0\).

\section{An exact certificate for the 82-state reference}\label{certificate}
The construction in Section~\ref{sec:target} and the inequalities above are analytic. For a separate finite check, the data \texttt{target82.json} encode \(S=(-m)\oplus(-I+\gamma A)\), the four columns \(X\), four rows \(Y\) and the pairing matrix \(J\) in port order \(\mm,0,+,-\). Take \(C=XJY\). To recover \eqref{gen}, one may also compute a right and a left Perron vector \(r,y\) of \((-S)^{-1}C\) and put \(l=y(-S)^{-1}\). The two scales cancel. The positive trial column for \(Y(-S)^{-1}XJ\) bounds the same Perron root between the least and greatest component ratios. Both lie in \((8,17)\), with difference below \(10^{-110}\).

For the ordinary submatrices \(Y_o,X_o\), the question is whether \(Y_o\ee^{uA}X_o\) equals \(\ee^tD_*(t)\) for every \(u=\gamma t\). When \(N=2\),
\[
 F=4\ee^{-u/2}-(3+u)\ee^{-u},\qquad
 G=\ee^{2u}/9+(8/9+2u/3)\ee^{-u}.
\]
Let \(p\) be the monic polynomial with the following multiset of roots,
\[
 -2,-2,-2,-3/2,-3/2,-1,-1,-1/2,0,1,1,3/2,2,4.
\]
The functions \(1,F,G,F^2,FG,G^2\) are annihilated by \(p(\partial_u)\). The rational identities \(p(A)X_o=0\) and equality of the nine derivatives of each order \(0,\ldots,13\) at zero certify the transfer by uniqueness for the differential equation. The companion script \texttt{verify.py} checks these identities, supports and scalar bounds by rational arithmetic. As a separate check on \eqref{sign}, replace \(1/2\) by a variable \(r\) and expand the derivative expression without denominators. Both sides have individual degrees at most \(2,6,2\) in \(a,b_0,r\), so a \(3\times7\times3\) interpolation grid suffices. No finite matrix check is used to bound the dimension of a competitor.

\section*{Author contributions and use of AI tools}
\begingroup\small Zhonghan Wang led the research and set its goals and verification criteria. He has checked and understood the arguments and results and takes responsibility for the paper. OpenAI Codex assisted with derivations, checked estimates and references, wrote the verification code and drafted most of the text in both languages.\par
Gemini Neon separately reviewed the mathematics of the English manuscript. A local Qwen3.5-4B model was used to challenge two short arguments. These checks do not constitute formal verification or peer review.\par\endgroup


\begin{thebibliography}{9}\raggedright
\small
\footnotesize\setlength{\itemsep}{2pt}
\bibitem{skinner}
D.~J. Skinner and J.~Dunkel.
Estimating entropy production from waiting time distributions.
\emph{Phys. Rev. Lett.} \textbf{127} (2021), 198101.
\href{https://doi.org/10.1103/PhysRevLett.127.198101}{doi:10.1103/PhysRevLett.127.198101}.
\bibitem{dobrynin}
A.~V. Dobrynin and A.~Stroujkova.
When time-reversible sensor records require hidden dissipation.
\href{https://arxiv.org/abs/2611.24898v1}{arXiv:2611.24898v1} (2026).
\bibitem{az}
M.~Aznagulov.
Thermodynamic realizability of hidden Markov processes: attainment, observable certificates, an architecture-independent floor, and the price of architecture.
\href{https://arxiv.org/abs/2609.14623v2}{arXiv:2609.14623v2} (2026).
\bibitem{gladden}
M.~Gladden.
The dissipation cost of approximating a reversible binary movie.
\href{https://hexagonmath.org/2612.03983v1}{Hexagon 2612.03983v1} (2026).
\bibitem{gao}
A.~Gao and W.~Gao.
Nonattainment of minimum entropy production for a binary renewal process.
\href{https://doi.org/10.5281/zenodo.25209636}{doi:10.5281/zenodo.25209636} (2026).
\bibitem{petkov}
S.~Petkov.
Entropy production under hidden-state reduction: exact safety and non-testability.
\href{https://hexagonmath.org/2611.00657v1}{Hexagon 2611.00657v1} (2026).
\bibitem{cao}
X.~Cao and W.~Xiao.
How much dissipation can a single trajectory certify?
\href{https://doi.org/10.5281/zenodo.25332687}{doi:10.5281/zenodo.25332687} (2026).
\bibitem{blaschke}
C.~Blaschke.
Lower confidence bounds on hidden entropy production from one labeled Markov jump trajectory.
\href{https://doi.org/10.5281/zenodo.25581222}{doi:10.5281/zenodo.25581222} (2026).
\bibitem{ht}
I.~Horv\'ath and M.~Telek.
A constructive proof of the phase-type characterization theorem.
\href{https://arxiv.org/abs/1502.00521}{arXiv:1502.00521} (2015).
\end{thebibliography}
\end{document}